\documentclass[11pt,a4paper]{article}
\usepackage[margin=24mm,footskip=11mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\hypersetup{pdftitle={A sharp frequency bound for weighted union-closed families},
  pdfauthor={Bogdan Dumitru},
  pdfsubject={Weighted union-closed families},
  pdfkeywords={union-closed families, Frankl's conjecture, product measures, intersection-closed families},
  pdflang={en},bookmarksnumbered=true}
\usepackage{etoolbox}
\apptocmd{\thebibliography}{%
  \raggedright
  \setlength{\itemsep}{0.9\baselineskip}%
  \setlength{\parsep}{0pt}%
  \interlinepenalty=10000\relax
}{ }{\PackageError{paper}{Cannot set bibliography spacing}{}}

\newtheorem{thml}{Theorem}

\newtheorem{mytheorem}{Theorem}[section]
\newtheorem{mylemma}[mytheorem]{Lemma}
\newtheorem{mycorollary}[mytheorem]{Corollary}
\theoremstyle{definition}
\newtheorem{myremark}[mytheorem]{Remark}
\newtheorem{myquestion}[mytheorem]{Question}
\numberwithin{equation}{section}
\newcommand{\F}{\mathcal F}
\newcommand{\K}{\mathcal K}
\newcommand{\HH}{\mathcal H}
\newcommand{\E}{\mathbb E}
\newcommand{\Pro}{\mathbb P}
\newcommand{\sm}{\setminus}
\newcommand{\eps}{\varepsilon}
\newcommand{\one}{\mathbf 1}
\newcommand{\cl}[1]{\overline{#1}}

\title{A sharp frequency bound for weighted union-closed families}
\author{Bogdan Dumitru}
\newcommand{\authoraddress}[2]{%
  \par\noindent #1\\
  Faculty of Mathematics and Computer Science, University of Bucharest, Romania\\
  \textit{Email address:} \href{mailto:#2}{\nolinkurl{#2}}\par\medskip}
\newcommand{\authoraddresses}{%
  \par\bigskip{\small
  \authoraddress{Bogdan Dumitru}{bogdan.dumitru@fmi.unibuc.ro}}}
\date{}
\begin{document}
\maketitle

\begin{abstract}
A family of sets is union-closed if it contains the union of any two of its members. Frankl's conjecture says that in every finite union-closed family with a nonempty member, some element belongs to at least half of the members.
We study a weighted version, in which each element $a$ has a weight $x_a>0$ and a set counts with the product of the weights of its elements.
We prove that if all weights are at least $1.55$, then such a family has an element $a$ for which the members containing $a$ carry at least the proportion $x_a/(1+x_a)$ of the total weight. For example, if each set $A$ is counted $2^{|A|}$ times, then the members containing some element carry at least two thirds of the total.
The proportion is best possible, as the family of all subsets of a finite set shows.
Aguilera proved the same result for weights at least $2.2932$. The case in which all weights are $1$ is Frankl's conjecture, which remains open.
The proof starts from Aguilera's method and adds a new correlation inequality. The theorem has been verified in Lean.
\end{abstract}

\section{Introduction}\label{sec:intro}

A family $\F$ of finite sets is \emph{union-closed} if $A\cup B\in\F$ for all $A,B\in\F$. Frankl's conjecture (1979) says that in every finite union-closed family with a nonempty member, some element lies in at least half of the members. We refer to Bruhn and Schaudt~\cite{BS} for a survey. The family of all subsets of a finite set shows that one cannot ask for more than half.
The conjecture is open. Gilmer~\cite{Gilmer} used entropy to prove the first constant lower bound for the proportion of the members that contain a most frequent element. This bound was soon sharpened to $(3-\sqrt5)/2\approx0.382$ \cite{AHS,CL,Pebody,Sawin}. Recent preprints raise it to $2/5$ and beyond \cite{YZ,Correia,Long,SZ,Dumitru,Wang}, and the largest value we know of is $0.4063$, due to Shao and Zhou~\cite{ShaoZhou}.

\paragraph{The weighted problem.} In this paper the members need not count equally. We give each element $a$ a real weight $x_a>0$, and a member $A$ counts with the product $\prod_{a\in A}x_a$. The empty set counts with $1$. For example, if all weights are $2$, then the members of the family $\{\varnothing,\{1\},\{1,2\}\}$ count with $1$, $2$ and $4$, and the members containing the element $1$ carry the proportion $6/7$ of the total weight $7$. If all weights are $1$, the members count equally.

In the family of all subsets of a finite set, adding $a$ to a set that does not contain it multiplies the weight of the set by $x_a$. Therefore the members containing $a$ carry the proportion $x_a/(1+x_a)$ of the total weight. The weighted form of Frankl's conjecture says that no other family does worse, which means that every finite union-closed family with a nonempty member has an element $a$ for which the members containing $a$ carry at least the proportion $x_a/(1+x_a)$ of the total weight. If all weights are $1$, the proportion is $1/2$, and the weighted form is Frankl's conjecture. Phan~\cite[Conjecture~3]{Phan} conjectured the weighted form for all real weights $x_a\ge1$. For equal weights $x<1$ it fails already for the family $\{\varnothing,\{1,2\}\}$, because $x^2/(1+x^2)<x/(1+x)$.

\paragraph{The result.} We prove the weighted form when all weights are larger than $s_*$, where $s_*=1.549595\ldots$ is the unique root in $[1.5,\infty)$ of
\begin{equation}\label{eq:sstar}
 s\Bigl((1+s)^{2/s}-(1+s)^{(1+s)/s^2}\Bigr)=1 .
\end{equation}
The number $s_*$ comes from the last step of the proof (Section~\ref{sec:end}). Our theorem allows an additional positive factor $v(A)$ that is \emph{increasing}, which means that $v(A)\le v(B)$ whenever $A\subseteq B$. The main case is $v=1$. We put
\[
 w(A)=v(A)\prod_{a\in A}x_a\qquad(A\in\F).
\]

\begin{thml}\label{thm:main}
Let $\F$ be a finite union-closed family of finite sets with a nonempty member, let $x_a>s_*$ for every element $a$, and let $v$ be positive and increasing on $\F$. Then there is an element $a\in\bigcup\F$ with
\begin{equation}\label{eq:main}
 \sum_{A\in\F,\;a\in A}w(A)\;\ge\;\frac{x_a}{1+x_a}\sum_{A\in\F}w(A).
\end{equation}
The inequality is strict for some $a$, unless $v$ is constant and $\F$ consists of all subsets of $\bigcup\F$.
\end{thml}

In the exceptional case equality holds in \eqref{eq:main} for all $a$ and all weights, and therefore the factor $x_a/(1+x_a)$ is best possible. We do not claim that the condition $x_a>s_*$ is necessary, and we know of no family for which \eqref{eq:main} fails with weights in $[1,s_*]$. Since weight $1$ is not covered, Theorem~\ref{thm:main} does not improve the lower bounds for Frankl's conjecture mentioned above. The theorem, the value of $s_*$ and the two corollaries below have been verified in Lean~4 (Section~\ref{sec:remarks}).

\paragraph{Two consequences.} If all weights are $2$, a member $A$ counts with $2^{|A|}$, which is the number of its subsets. In this case Theorem~\ref{thm:main} with $v=1$ is a statement about pairs of sets.

\begin{mycorollary}\label{cor:two}
Let $\F$ be a finite union-closed family with a nonempty member. Then some element $a$ belongs to $A$ for at least two thirds of the pairs $(A,B)$ with $A\in\F$ and $B\subseteq A$.
\end{mycorollary}

In the second consequence the members count equally, as in Frankl's conjecture, but the elements come in classes, and the elements of a class are interchangeable.

\begin{mycorollary}\label{cor:copies}
Let $\F$ be a finite union-closed family with a nonempty member. Suppose that $\bigcup\F$ is partitioned into classes of size at least two, and that whether a subset of $\bigcup\F$ belongs to $\F$ depends only on which classes it meets. Then some element lies in at least half of the members of $\F$.
\end{mycorollary}

\begin{proof}
Each class is met by some member. For $A\in\F$ let $A'$ be the set of the classes met by $A$, and let $\F'=\{A':A\in\F\}$. The family $\F'$ is union-closed because $(A\cup B)'=A'\cup B'$. A class $C$ has $2^{|C|}-1$ nonempty subsets, and therefore a set of classes $\mathcal M\in\F'$ comes from $\prod_{C\in\mathcal M}(2^{|C|}-1)$ members of $\F$. Hence counting the members of $\F$ amounts to giving the class $C$ the weight $x_C=2^{|C|}-1\ge3$ in $\F'$.
By Theorem~\ref{thm:main} some class $C$ is met by at least the proportion $x_C/(1+x_C)=1-2^{-|C|}$ of the members of $\F$. Among the members that meet $C$, a fixed element of $C$ belongs to the proportion $2^{|C|-1}/(2^{|C|}-1)$. The product of the two proportions is $1/2$.
\end{proof}

\paragraph{Earlier results.} Aguilera~\cite[Theorem~1]{Aguilera} proved Theorem~\ref{thm:main} for weights $x_a\ge2.29316\ldots$, where the number is the positive root of $\ln(1+s)=(1+s)\ln(1+1/s)$. We know of no earlier proof of \eqref{eq:main} for weights below $2.2931$. The weights in the proof of Corollary~\ref{cor:copies} are at least $3$, and therefore this corollary already follows from Aguilera's theorem, although we have not seen it stated.

Two other results give a smaller proportion. Zargar~\cite[Theorem~1.2]{Zargar} considered weights of the form $k/m$ with integers $k\ge5$ and $1\le m\le\sqrt k$, which may differ from element to element, and proved that the members containing some element carry at least \emph{half} of the total weight. All these weights are at least $5/2$. Alderliefste~\cite{Alderliefste} obtained a proportion larger than $0.50002$ when all weights are at least $e^{0.46322}\approx1.5892$, by an entropy argument with a computer-assisted estimate. For these weights Theorem~\ref{thm:main} gives a proportion larger than $0.61$.

Phan~\cite{Phan} derived the weighted form from Frankl's conjecture for integer weights of the form $2^t-1$, by replacing an element of weight $2^t-1$ by the nonempty subsets of a set of $t$ copies, and stated it for real weights in a different but equivalent form. Gendler~\cite{Gendler} extended a theorem of Karpas~\cite{Karpas} on dense families to weighted cubes. Aguilera~\cite{AguileraW} showed that Frankl's conjecture implies the proportion $1/2$ for all positive increasing weights on the members.

\paragraph{The idea of the proof.} We describe the case $v=1$. The complements of the members of $\F$ form a family $\K$ that is closed under intersection. Let $X$ be a random member of $\K$, chosen with probability proportional to the weight of its complement. We have to find an element $i$ with $\Pro(i\in X)\le q_i$, where $q_i=1/(1+x_i)$.

The first step is due to Aguilera and replaces $X$ by a random set whose law is easier to handle (Section~\ref{sec:gen}). We go through the elements one by one. Whenever the other elements that are still present force $i$ to belong to $X$, a coin decides whether $i$ is kept. The result is a random subset $Y$ of $X$, and $X$ can be recovered from it as the smallest member of $\K$ that contains $Y$. Up to normalization, the law of $Y$ is a product law restricted to the subsets of the members of $\K$, with an additional factor $q_i$ for each element $i$ that was forced. Let $r_i=\Pro(i\in Y)$, and let $c_i$ be the probability that $i$ was forced. These numbers determine $\Pro(i\in X)$.

The second step is an inequality between the numbers $r_i$ and $c_i$. If no element of a given set $U$ is forced for $Y$, then none of them is forced for a subset of $Y$. The event that no element of $U$ is forced is therefore decreasing, and Harris' inequality bounds the mean of a decreasing function on this event from below. We replace Harris' inequality by a bound of the same kind that contains a function of each single coordinate, and these functions can be chosen (Section~\ref{sec:corr}). We choose them according to the numbers $r_i$ and obtain an inequality that is stronger than the one Aguilera used (Section~\ref{sec:mainineq}).

In the last step we suppose that $\Pro(i\in X)\ge q_i$ for all $i$. If all weights are larger than $s_*$, an estimate in one variable shows that this assumption contradicts the inequality, except in the case of equality (Section~\ref{sec:end}). A general function $v$ adds factors of the same kind to the law of $Y$, and the proof is the same.

\section{The dual form and notation}\label{sec:dual}

Let $n\ge1$ and $[n]=\{1,\dots,n\}$. We identify a subset $y$ of $[n]$ with the vector $(y_1,\dots,y_n)\in\{0,1\}^n$, where $y_i=1$ means $i\in y$. A function $f$ on a family of sets is increasing if $f(x)\le f(y)$ whenever $x\subseteq y$, and decreasing if $-f$ is increasing. A \emph{down-set} is a family that contains with $y$ all subsets of $y$.

For $i\in[n]$ let $s_i>0$ be real, and put $q_i=1/(1+s_i)$, $p_i=1-q_i$. Let $\pi$ be the law of the random subset of $[n]$ that contains each $i$ independently with probability $q_i$. For a family $\mathcal E$ of sets, $\pi(\mathcal E)$ denotes its probability. In terms of complements, Theorem~\ref{thm:main} takes the following form.

\begin{mytheorem}\label{thm:dual}
Let $s_i>s_*$ for all $i\in[n]$. Let $\K$ be a family of subsets of $[n]$ that is closed under intersection and contains $\varnothing$, and let $\omega:\K\to(0,\infty)$ be decreasing. Let $X$ be a random member of $\K$ with $\Pro(X=x)=\pi(x)\omega(x)/Z$, where $Z=\sum_{x\in\K}\pi(x)\omega(x)$. Then $\Pro(i\in X)<q_i$ for some $i\in[n]$, unless $\K$ consists of all subsets of $[n]$ and $\omega$ is constant.
\end{mytheorem}

Theorem~\ref{thm:dual} implies Theorem~\ref{thm:main}. To see this, let $\bigcup\F=[n]$, $s_a=x_a$, $\K=\{[n]\sm A:A\in\F\}$ and $\omega([n]\sm A)=v(A)$. Then $[n]\in\F$, and therefore $\varnothing\in\K$. Moreover $\pi([n]\sm A)=\prod_{a\in A}x_a\cdot\prod_{i\in[n]}q_i$ because $p_a=x_aq_a$. Hence $\Pro(a\in X)$ is the proportion of the total weight carried by the members of $\F$ that do not contain $a$, and $\Pro(a\in X)<q_a$ is \eqref{eq:main} with strict inequality. In the exceptional case $\F$ consists of all subsets of $[n]$ and $v$ is constant, and then \eqref{eq:main} holds with equality for all $a$.

\paragraph{Notation.} Put $h_i=-\ln q_i=\ln(1+s_i)$ and $L_i=-\ln p_i=\ln(1+1/s_i)$. For $0\le t\le1$ let
\[
 k_i(t)=t\ln\frac t{q_i}+(1-t)\ln\frac{1-t}{p_i},
\]
with $0\ln0=0$. The number $k_i(t)$ is the divergence of a coin with success probability $t$ from a coin with success probability $q_i$, and therefore $k_i\ge0$. The definitions give
\begin{equation}\label{eq:Lk}
 L_i-k_i(t)=-(1-t)\ln(1-t)-t\ln\frac{p_it}{q_i}.
\end{equation}
We also put $0^0=1$, and $\E_\pi$ is the expectation for a random set $y$ with the law $\pi$.

Let $\mathcal E$ be a nonempty down-set, and let $y$ have the law $\pi(\,\cdot\,|\,\mathcal E)$. Then $\Pro(y_i=1)\le q_i$, because given the other coordinates, $y_i$ is either forced to be $0$ or has its original law. We put
\begin{equation}\label{eq:Ddef}
 D_i(\mathcal E)=1-\frac{\pi(y_i=1\,|\,\mathcal E)}{q_i}\in[0,1].
\end{equation}
The number $D_i(\mathcal E)$ measures how much the event $\mathcal E$ lowers the probability of $i\in y$.

\section{The random generator}\label{sec:gen}

This section is due to Aguilera~\cite[Section~3]{Aguilera}, and we include the proofs. The aim is to replace $X$ by a random subset $Y$ of $X$ that determines $X$ and whose law differs from a product law by explicit factors. The $s_i>0$ are arbitrary, and $\K$, $\omega$, $X$ are as in Theorem~\ref{thm:dual}. Let
\[
 \HH=\{y:\;y\subseteq x\text{ for some }x\in\K\}.
\]
The family $\HH$ is a down-set. For $y\in\HH$ let $\cl y$ be the intersection of all $x\in\K$ with $x\supseteq y$. Since $\K$ is closed under intersection, $\cl y$ is the smallest member of $\K$ that contains $y$. The map $y\mapsto\cl y$ is increasing, $\cl x=x$ for $x\in\K$, and $\cl\varnothing=\varnothing$ because $\varnothing\in\K$.
Write $y_{<i}=y\cap\{1,\dots,i-1\}$ and $y_{>i}=y\cap\{i+1,\dots,n\}$. For $i\in[n]$ and $y\in\HH$ let
\[
 G_i(y)=1\ \text{ if }\ i\in\cl{y_{<i}\cup(\cl y)_{>i}},\qquad G_i(y)=0\ \text{ otherwise.}
\]
The functions $G_i$ are increasing, and $G_i(\varnothing)=0$.

\begin{mylemma}\label{lem:gen}
\begin{enumerate}\setlength{\itemsep}{2pt}\setlength{\parskip}{0pt}
\item[\textup{(a)}] $\cl y=y\cup\{i:G_i(y)=1\}$ for every $y\in\HH$.
\item[\textup{(b)}] There is a random $Y\in\HH$ with
\begin{equation}\label{eq:lawY}
 \Pro(Y=y)=\frac1Z\,\pi(y)\,\omega(\cl y)\prod_{i=1}^nq_i^{G_i(y)}\qquad(y\in\HH)
\end{equation}
such that $m_i=\Pro(i\in X)$, $r_i=\Pro(i\in Y)$ and $c_i=\Pro(G_i(Y)=1)$ satisfy
\begin{equation}\label{eq:mrc}
 m_i=r_i+p_ic_i,\qquad r_i\ge q_ic_i\qquad(i\in[n]).
\end{equation}
\end{enumerate}
\end{mylemma}
\begin{proof}
(a) Let $z=y_{<i}\cup(\cl y)_{>i}$. Since $z\subseteq\cl y$, also $\cl z\subseteq\cl y$, and therefore $G_i(y)=1$ implies $i\in\cl y$. Conversely, if $i\in\cl y$ and $i\notin y$, then $y\subseteq z$. In this case $\cl z=\cl y$ contains $i$, and $G_i(y)=1$.

(b) Start with $X$ and visit $i=1,\dots,n$ in this order. If $i\in\cl{Y_{<i}\cup X_{>i}}$, toss a new coin that shows $1$ with probability $q_i$, and let $Y_i$ be the result. Otherwise let $Y_i=X_i$. We claim that
\begin{equation}\label{eq:inv}
 \cl{Y_{\le i}\cup X_{>i}}=X
\end{equation}
holds for $i=0,\dots,n$. For $i=0$ this is $\cl X=X$. Suppose that \eqref{eq:inv} holds for $i-1$, and let $z=Y_{<i}\cup X_{>i}$. Then $z\subseteq X$. If $i\in\cl z$, then $i\in X$ and $X=\cl{z\cup\{i\}}=\cl z$, and \eqref{eq:inv} holds for $i$ whatever the coin shows. If $i\notin\cl z$, nothing changes. Hence $\cl Y=X$ at the end, and a coin is tossed at $i$ if and only if $G_i(Y)=1$.

Let $y\in\HH$. If $Y=y$, then $X=\cl y$. Conversely, let $X=\cl y$. Then $Y=y$ if and only if, for each $i$ with $G_i(y)=1$, the coin at $i$ shows $y_i$. This equivalence follows by induction on $i$. If $Y_{<i}=y_{<i}$, then a coin is tossed at $i$ if and only if $G_i(y)=1$, and if $G_i(y)=0$, then $X_i=y_i$ by~(a). Hence $\Pro(Y=y)$ is $\pi(\cl y)\,\omega(\cl y)/Z$ times the product of the probabilities of these results. By (a), $\cl y$ and $y$ differ only at places $i$ with $G_i(y)=1$, and $\cl y$ contains all these $i$. At such a place the factor $q_i$ of $\pi(\cl y)$ remains, and the coin supplies the factor of $\pi(y)$. We obtain \eqref{eq:lawY}.

A coin is tossed at $i$ only if $i\in X$, and the decision to toss it does not depend on its result. Hence $m_i=c_i+\Pro(\text{no coin at }i,\ i\in X)$ and $r_i=q_ic_i+\Pro(\text{no coin at }i,\ i\in X)$, and \eqref{eq:mrc} follows.
\end{proof}

The factor $\omega(\cl y)$ can be written in the same form as the other factors. The function $u(y)=-\ln\omega(\cl y)$ is increasing on $\HH$. Let $u_0<u_1<\dots<u_\ell$ be its values. The smallest value is $u_0=u(\varnothing)$. For $1\le t\le\ell$ put $h_{n+t}=u_t-u_{t-1}>0$, and let $G_{n+t}(y)=1$ if $u(y)\ge u_t$ and $G_{n+t}(y)=0$ otherwise. These functions are increasing and vanish at $\varnothing$. With $J=\{1,\dots,n+\ell\}$, \eqref{eq:lawY} becomes
\begin{equation}\label{eq:lawJ}
 \Pro(Y=y)\;\propto\;\pi(y)\exp\Bigl(-\sum_{j\in J}h_jG_j(y)\Bigr)\qquad(y\in\HH).
\end{equation}
If $\omega$ is constant, then $\ell=0$ and $J=[n]$. We put $c_j=\Pro(G_j(Y)=1)$ for all $j\in J$. Since $\Pro(Y=\varnothing)>0$, we have $c_j<1$.

\section{A correlation inequality}\label{sec:corr}

In Section~\ref{sec:mainineq} we need a lower bound for the mean of a decreasing function $f\ge0$ on a decreasing event $\mathcal E$. Harris' inequality $\E_\pi[f\one_{\mathcal E}]\ge\E_\pi[f]\,\pi(\mathcal E)$ is such a bound, and Aguilera's proof for weights $x_a\ge2.29316\ldots$ uses it. To reach smaller weights we need more. The following lemma replaces the number $\pi(\mathcal E)$ by a product of functions of single coordinates that can be chosen. It holds for all product laws $\pi$ with $q_i\in(0,1)$ and $p_i=1-q_i$.

\begin{mylemma}\label{lem:prod}
For every $i\in[n]$ let $g_i(0),g_i(1)\ge0$ with $p_ig_i(0)+q_ig_i(1)=p_i$. Let $\mathcal E$ be a nonempty down-set, $e_i=D_i(\mathcal E)$, and let $f\ge0$ be a decreasing function on the subsets of $[n]$. Then
\begin{equation}\label{eq:prod}
 \E_\pi\Bigl[f(y)\prod_{i=1}^ng_i(y_i)^{e_i}\Bigr]\le\E_\pi\bigl[f(y)\one_{\mathcal E}(y)\bigr].
\end{equation}
\end{mylemma}
\begin{proof}
We use induction on $n$. For $n=0$ both sides are equal. Write $p,q,g,e$ for $p_1,q_1,g_1,e_1$. For $b\in\{0,1\}$ let $\mathcal E_b$ and $f_b$ be the sections of $\mathcal E$ and $f$ at $y_1=b$. They are a down-set and a decreasing function in the other coordinates, and $\mathcal E_0\supseteq\mathcal E_1$, $f_0\ge f_1$ and $\mathcal E_0\ne\varnothing$. In this proof $\E$ is the expectation over the other coordinates, and $D_i(\mathcal E_b)$, $i\ge2$, is formed with their product law.

Let $\alpha=\pi(y_1=1\,|\,\mathcal E)=q(1-e)$. Then $e_i=(1-\alpha)D_i(\mathcal E_0)+\alpha D_i(\mathcal E_1)$ for $i\ge2$. If $\mathcal E_1=\varnothing$, then $\alpha=0$, and here and below the terms and factors with $\alpha$ and $\mathcal E_1$ are omitted. Hence $\prod_{i\ge2}g_i(y_i)^{e_i}=P_0^{1-\alpha}P_1^{\alpha}$ with $P_b=\prod_{i\ge2}g_i(y_i)^{D_i(\mathcal E_b)}$. Let $R_{bd}=\E[f_b\one_{\mathcal E_d}]$ for $b,d\in\{0,1\}$. By H\"older's inequality and the induction hypothesis for $\mathcal E_d$ and $f_b$,
\[
 \E\Bigl[f_b\prod_{i\ge2}g_i(y_i)^{e_i}\Bigr]\le R_{b0}^{1-\alpha}R_{b1}^{\alpha}.
\]
If $R_{00}=0$, then all $R_{bd}$ are $0$ and \eqref{eq:prod} holds. Otherwise we may scale $f$ so that $R_{00}=1$. Put $\lambda=R_{01}$, $\mu=R_{11}$ and $\nu=R_{10}$. Then $0\le\mu\le\lambda\le1$ and $\nu\le1$, and
\begin{equation}\label{eq:zy}
 1-\lambda=\E[f_0\one_{\mathcal E_0\sm\mathcal E_1}]\ge\E[f_1\one_{\mathcal E_0\sm\mathcal E_1}]=\nu-\mu .
\end{equation}
We have to show that
\begin{equation}\label{eq:four}
 p\,g(0)^e\lambda^\alpha+q\,g(1)^e\nu^{1-\alpha}\mu^\alpha\;\le\;p+q\mu .
\end{equation}
If $e=1$, then $\alpha=0$, and the left side is $p\,g(0)+q\,g(1)\nu\le p$. Let $e<1$. Then $\alpha/(1-e)=q$ and $(1-\alpha)/(1-e)=p+e/(1-e)\ge p$. By H\"older's inequality with the exponents $1/e$ and $1/(1-e)$ (for $e=0$ there is nothing to do) and by $\nu\le1$, the left side of \eqref{eq:four} is at most
\[
 \bigl(p\,g(0)+q\,g(1)\bigr)^e\bigl(p\,\lambda^q+q\,\nu^p\mu^q\bigr)^{1-e}=p^e\bigl(p\,\lambda^q+q\,\nu^p\mu^q\bigr)^{1-e}.
\]
Now $\lambda^q\le1-q(1-\lambda)$, and $\nu^p\mu^q\le p\nu+q\mu\le\mu+p(1-\lambda)$ by \eqref{eq:zy}. Adding these estimates with the factors $p$ and $q$ gives $p\,\lambda^q+q\,\nu^p\mu^q\le p+q\mu$. Therefore the left side of \eqref{eq:four} is at most $p^e(p+q\mu)^{1-e}\le p+q\mu$.
\end{proof}

The choice $g_i(0)=g_i(1)=p_i$ gives $\E_\pi[f\one_{\mathcal E}]\ge\E_\pi[f]\prod_ip_i^{e_i}$. In the next section we choose the $g_i$ according to the law of $Y$.

\section{The main inequality}\label{sec:mainineq}

In this section we prove an inequality between the numbers $r_i$ and $c_j$ that holds for all weights. The proof uses only the following properties. The family $\HH$ is a down-set with $\varnothing\in\HH$, the functions $G_j:\HH\to\{0,1\}$, $j\in J$, are increasing with $G_j(\varnothing)=0$, the numbers $h_j$ are positive, and $Y$ has the law \eqref{eq:lawJ}. As before, $r_i=\Pro(i\in Y)$ and $c_j=\Pro(G_j(Y)=1)$.

\begin{mytheorem}\label{thm:ineq}
Let $\delta_i=1-r_i/q_i$ for $i\in[n]$. Then $0\le\delta_i\le1$ and
\begin{equation}\label{eq:ineq}
 \sum_{j\in J}h_jc_j(1-c_j)\;\le\;\sum_{i=1}^n\delta_i\bigl(L_i-k_i(r_i)\bigr).
\end{equation}
\end{mytheorem}
Without the terms $k_i(r_i)$ this inequality is Lemma~3 of Aguilera~\cite{Aguilera}. Since $\delta_i\ge0$ and $k_i\ge0$, these terms make the right side smaller. They come from the choice of the functions $g_i$ in Lemma~\ref{lem:prod}. The events $\mathcal E_U$ below and the expansion \eqref{eq:expand} are also used in the proof of Aguilera's lemma.

For the proof put $h(S)=\sum_{j\in S}h_j$ and $\sigma_S=\prod_{j\in S}(e^{h_j}-1)$ for $S\subseteq J$, and $A(y)=\{j\in J:G_j(y)=0\}$ for $y\in\HH$. Then
\[
 \Pro(Y=y)=\frac{\pi(y)\,e^{h(A(y))}}N\qquad(y\in\HH),\qquad N=\sum_{y\in\HH}\pi(y)\,e^{h(A(y))}.
\]
For $U\subseteq J$ let $\mathcal E_U=\{y\in\HH:U\subseteq A(y)\}$. The family $\mathcal E_U$ is a down-set that contains $\varnothing$. Expanding the product of the factors $1+(e^{h_j}-1)$, $j\in S\cap A(y)$, we get
\begin{equation}\label{eq:expand}
 \sum_{U\subseteq S}\sigma_U\one_{\mathcal E_U}(y)=e^{h(S\cap A(y))}\qquad(S\subseteq J,\ y\in\HH).
\end{equation}
For $S=J$ we multiply by $\pi(y)$ and sum over all $y\in\HH$, and over those with $i\in y$. The results are $\sum_{U\subseteq J}\sigma_U\,\pi(\mathcal E_U)=N$ and $\sum_{U\subseteq J}\sigma_U\,\pi(\mathcal E_U)\,\pi(y_i=1\,|\,\mathcal E_U)=Nr_i$. With \eqref{eq:Ddef} we obtain
\begin{equation}\label{eq:sumD}
 \sum_{U\subseteq J}\sigma_U\,\pi(\mathcal E_U)\,D_i(\mathcal E_U)=N\Bigl(1-\frac{r_i}{q_i}\Bigr)=N\delta_i .
\end{equation}
The left side is nonnegative, and therefore $r_i\le q_i$ and $0\le\delta_i\le1$.

\begin{mylemma}\label{lem:S}
Let $a_i=L_i-k_i(r_i)$. For every $S\subseteq J$,
\begin{equation}\label{eq:S}
 e^{h(S)}\sum_{j\in S}h_jc_j\;\le\;\sum_{U\subseteq S}\sigma_U\sum_{i=1}^nD_i(\mathcal E_U)\,a_i .
\end{equation}
\end{mylemma}
\begin{proof}
Let $g_i(0)=1-r_i$ and $g_i(1)=p_ir_i/q_i$. Then $p_ig_i(0)+q_ig_i(1)=p_i$. For $U\subseteq S$ let $\psi_U(y)=\prod_{i=1}^ng_i(y_i)^{D_i(\mathcal E_U)}$. Let $f(y)=e^{h(A(y)\sm S)}$ for $y\in\HH$ and $f(y)=0$ for all other $y$. The function $f$ is decreasing. By Lemma~\ref{lem:prod}, $\E_\pi[f\psi_U]\le\E_\pi[f\one_{\mathcal E_U}]$. We multiply by $\sigma_U$, sum over $U\subseteq S$, and use \eqref{eq:expand}. The result is
\[
 \sum_{U\subseteq S}\sigma_U\,\E_\pi[f\psi_U]\le\sum_{y\in\HH}\pi(y)\,e^{h(A(y)\sm S)}\,e^{h(A(y)\cap S)}=N .
\]
For $y\in\HH$ we have $h(A(y)\sm S)=h(A(y))-h(S)+\sum_{j\in S}h_jG_j(y)$, and therefore $\pi(y)f(y)=N\,\Pro(Y=y)\,e^{-h(S)}\exp\bigl(\sum_{j\in S}h_jG_j(y)\bigr)$. Hence
\[
 \sum_{U\subseteq S}\sigma_U\,\E\Bigl[\exp\Bigl(\sum_{j\in S}h_jG_j(Y)\Bigr)\psi_U(Y)\Bigr]\le e^{h(S)} .
\]
With probability $1$ all $g_i(Y_i)$ are positive, because $r_i\le q_i<1$, and $r_i>0$ if $Y_i=1$ is possible. Therefore we can apply the inequality $t\ge1+\ln t$ to the numbers in the brackets. By \eqref{eq:Lk},
\[
 \E\ln g_i(Y_i)=(1-r_i)\ln(1-r_i)+r_i\ln\frac{p_ir_i}{q_i}=-a_i,
\]
and we obtain
\[
 \sum_{U\subseteq S}\sigma_U\Bigl(1+\sum_{j\in S}h_jc_j-\sum_{i=1}^nD_i(\mathcal E_U)\,a_i\Bigr)\le e^{h(S)} .
\]
Finally $\sum_{U\subseteq S}\sigma_U=e^{h(S)}$ by \eqref{eq:expand} with $y=\varnothing$, and \eqref{eq:S} follows.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:ineq}]
For $y\in\HH$ we use \eqref{eq:S} with $S=A(y)$, multiply it by $\pi(y)$, and sum over $y\in\HH$. Since $\pi(y)\,e^{h(A(y))}=N\,\Pro(Y=y)$ and $\Pro(j\in A(Y))=1-c_j$, the left side becomes $N\sum_{j\in J}h_jc_j(1-c_j)$. On the right, $U\subseteq A(y)$ means $y\in\mathcal E_U$. By \eqref{eq:sumD} the right side becomes
\[
 \sum_{U\subseteq J}\sigma_U\,\pi(\mathcal E_U)\sum_{i=1}^nD_i(\mathcal E_U)\,a_i=N\sum_{i=1}^n\delta_ia_i .\qedhere
\]
\end{proof}

\section{End of the proof}\label{sec:end}

To prove Theorem~\ref{thm:dual} we suppose that $\Pro(i\in X)\ge q_i$ for all $i$, and compare the terms with index $i$ on the two sides of \eqref{eq:ineq}. The comparison leads to a function $\Psi$ of one variable, and the condition $s_i>s_*$ is what makes $\Psi$ positive.

For $s>0$ let $q=1/(1+s)$, $p=1-q$, and let $h,L,k$ be as in Section~\ref{sec:dual}, without the index. For $0\le\delta<1$ put
\begin{equation}\label{eq:Psi}
 \Psi(\delta)=h\Bigl(1-\frac\delta s\Bigr)-sL+s\,k\bigl(q(1-\delta)\bigr).
\end{equation}

\begin{mylemma}\label{lem:Psi}
Equation \eqref{eq:sstar} has exactly one root $s_*$ in $[1.5,\infty)$, and $1.5<s_*<1.55$. If $s>s_*$, then $\Psi(\delta)>0$ for $0\le\delta<1$.
\end{mylemma}
\begin{proof}
Since $sq=p$, we have $s\,k(q(1-\delta))=p\,\varphi(\delta)$ with
\[
 \varphi(\delta)=(1-\delta)\ln(1-\delta)+(s+\delta)\ln\Bigl(1+\frac\delta s\Bigr),\qquad \varphi'(\delta)=\ln\frac{1+\delta/s}{1-\delta} .
\]
As $\varphi'$ is increasing, $\Psi$ is convex. As $\varphi(0)=0$ and $\varphi'\ge0$, we have $\varphi\ge0$. The derivative $\Psi'$ vanishes where $\varphi'(\delta)=h/(sp)=h(1+s)/s^2$, that is, where
\[
 \frac{1+\delta/s}{1-\delta}=B:=(1+s)^{(1+s)/s^2}.
\]
Let $\delta_0$ be this point. Then $1-\delta_0=(1+s)/(1+sB)$ and $\varphi(\delta_0)=(1+s)\ln(1-\delta_0)+(s+\delta_0)\ln B$. With $L=h-\ln s$ we get
\begin{equation}\label{eq:min}
 \min_{0\le\delta<1}\Psi(\delta)=\Psi(\delta_0)=2h+s\ln s-s\ln(1+sB)=:M(s).
\end{equation}
Therefore $M(s)>0$ is equivalent to $s(1+s)^{2/s}>1+sB$, and $M(s)=0$ is \eqref{eq:sstar}.

\emph{$M$ is increasing for $s\ge1.5$.} First we show that $\delta_0\le p$, or equivalently $B\le2+s$. If $s\ge1.619$, then $(1+s)/s^2<1$ and $B<1+s$. If $1.5\le s\le1.619$, then $B\le2.619^{10/9}<3$. Since $\delta_0$ is a critical point, $M'(s)$ is the partial derivative of $\Psi$ with respect to $s$ at $\delta=\delta_0$. For $0\le\delta\le p$,
\begin{align*}
 \frac{\partial\Psi}{\partial s}
 &=q\Bigl(1-\frac\delta s\Bigr)+\frac{h\delta}{s^2}-(L-q)+\frac{\varphi(\delta)}{(1+s)^2}+p\Bigl(\ln\Bigl(1+\frac\delta s\Bigr)-\frac\delta s\Bigr)\\
 &\ge(2q-L)+\frac\delta s\Bigl(\frac hs-q-\frac{p\delta}{2s}\Bigr),
\end{align*}
because $\varphi\ge0$ and $\ln(1+t)-t\ge-t^2/2$ for $t\ge0$. By convexity of $1/t$ we have $L=\int_s^{s+1}\frac{dt}t<\frac12\bigl(\frac1s+\frac1{1+s}\bigr)$, and hence $2q-L>\frac{2s-1}{2s(1+s)}>0$. Finally $h=-\ln(1-p)\ge p+p^2/2$ and $p/s=q$ give $h/s-q\ge pq/2=p^2/(2s)\ge p\delta/(2s)$. We conclude that $M'(s)>0$.

\emph{Numerical values.} For $s=1.55$ we have $(1+s)^{2/s}>3.3463$ and $B<2.7009$. Since $1.55\,(3.3463-2.7009)>1$, it follows that $M(1.55)>0$. For $s=1.5$ we have $(1+s)^{2/s}<3.3932$ and $B>2.7679$. Since $1.5\,(3.3932-2.7679)<1$, it follows that $M(1.5)<0$. Hence $M$ has exactly one zero $s_*$ in $[1.5,\infty)$, it lies in $(1.5,1.55)$, and $\Psi\ge M(s)>0$ for $s>s_*$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:dual}]
Suppose that $m_i\ge q_i$ for all $i\in[n]$. Let $\delta_i=1-r_i/q_i\ge0$ as in Theorem~\ref{thm:ineq}. We look at one $i\in[n]$ and drop the index. By \eqref{eq:mrc}, $r=m-pc\ge q-pc$ and hence $\delta\le sc$. Also $r\ge qc$ and hence $\delta\le1-c$. Together we have
\begin{equation}\label{eq:range}
 \frac\delta s\le c\le1-\delta ,\qquad\text{and therefore}\qquad\delta\le\frac s{1+s}=p .
\end{equation}
We claim that $h\,c(1-c)\ge\delta(L-k(r))$, with equality only if $\delta=c=0$. If $\delta=0$, the claim holds since $c<1$. Let $\delta>0$. The function $c(1-c)$ is concave, and therefore on the interval in \eqref{eq:range} it is at least the smaller one of $\frac\delta s(1-\frac\delta s)$ and $\delta(1-\delta)$. The first is at most the second, because $s-\delta\le s^2(1-\delta)$ is equivalent to $\delta\le p$ for $s>1$. Since $r=q(1-\delta)$,
\[
 h\,c(1-c)-\delta(L-k(r))\ge\frac\delta s\Bigl(h\Bigl(1-\frac\delta s\Bigr)-sL+s\,k(q(1-\delta))\Bigr)=\frac\delta s\Psi(\delta)>0
\]
by Lemma~\ref{lem:Psi}, and the claim is proved.

The terms of \eqref{eq:ineq} with $j>n$ are nonnegative. By the claim, \eqref{eq:ineq} is possible only if $\delta_i=c_i=0$ for all $i\in[n]$ and $c_j(1-c_j)=0$ for all $j>n$. Since $c_j<1$, all $c_j$ are $0$. Each $y\in\HH$ has positive probability in \eqref{eq:lawJ}, and therefore $G_j=0$ on $\HH$ for all $j\in J$. For $j\le n$ this gives $\cl y=y$ for all $y\in\HH$ by Lemma~\ref{lem:gen}(a), and $\K=\HH$ is a down-set. If $\ell\ge1$, then $G_{n+1}(y)=1$ for the sets $y$ with $u(y)=u_1$, which is a contradiction. Hence $\ell=0$ and $\omega$ is constant.

Finally $m_i=r_i=q_i$. Let $\K_0\supseteq\K_1$ be the sections of $\K$ at $x_i=0$ and $x_i=1$, and let $\pi'$ be the product law of the other coordinates. Then
\[
 q_i=m_i=\frac{q_i\,\pi'(\K_1)}{p_i\,\pi'(\K_0)+q_i\,\pi'(\K_1)}.
\]
It follows that $\pi'(\K_0)=\pi'(\K_1)$ and $\K_0=\K_1$. Hence for all $i$ we can add $i$ to a member of $\K$ or remove it and stay in $\K$. Since $\varnothing\in\K$, all subsets of $[n]$ belong to $\K$.
\end{proof}

\section{Remarks}\label{sec:remarks}

\paragraph{The number $s_*$.} Theorem~\ref{thm:ineq} holds for all weights, and the bound on the weights enters in Section~\ref{sec:end}. For equal weights $s$ with $1.5\le s<s_*$, the numbers $\delta=\delta_0$ and $c=\delta_0/s$ satisfy \eqref{eq:range} and make the corresponding term negative. Therefore Theorem~\ref{thm:ineq} and \eqref{eq:mrc} alone do not suffice for these weights.

\begin{myquestion}
Does \eqref{eq:main} hold for $v=1$ and all weights $x_a\ge1.5$? Phan's conjecture asks the same for all $x_a\ge1$.
\end{myquestion}

\paragraph{Small families.} We checked by computer that the conclusion of Theorem~\ref{thm:dual} also holds for small families with equal weights below $s_*$. The check covers all intersection-closed families of subsets of $[n]$ that contain $\varnothing$, for $n\le5$, with $\omega=1$ and with all weights equal to one of the ten values $1.05,1.10,\dots,1.50$. For $n=5$ there are $2\,747\,402$ such families. The program goes through the subsets of $[n]$ in the order of their binary codes. The code of $x\cap y$ is not larger than the code of $x$, and therefore the sets already chosen decide whether $x$ can be added. In this way each family is found once. The probabilities are compared in exact integer arithmetic. The program \texttt{numerics/small\_families.c} is in the repository given below.

\begin{myremark}[Closure for almost all pairs]
Theorem~\ref{thm:dual} does not extend to families that are closed under intersection only for almost all pairs of members, where ``almost all'' refers to two independent members with the law of $X$. Let all $q_i=q\in(0,1)$ and $\omega=1$, write $k$ for $k_i$, and let $\alpha=q+\eps$, $\beta=q-2\eps$, where $\eps>0$ is small depending on $q$. Let $\K_n$ consist of the subsets of $[n]$ of size $\lfloor\alpha n\rfloor$ and those of size at most $\beta n$. Since $k(\beta)>k(\alpha)$, almost all of the mass lies on the sets of size $\lfloor\alpha n\rfloor$, and therefore $\Pro(i\in X)\to\alpha>q$ for all $i$. For two independent members, however, $|X\cap X'|$ is concentrated near $\alpha^2n<\beta n$. Hence $X\cap X'\in\K_n$ with probability at least $1-e^{-\eta n}$ for some $\eta=\eta(q,\eps)>0$ and all large $n$. The constant $(3-\sqrt5)/2$ behaves differently, because for weight $1$ it holds approximately in this setting~\cite{CL}. Our proof uses closure for \emph{all} pairs once, in the statement that $\cl y$ belongs to $\K$.
\end{myremark}

\paragraph{Lean formalization.}
A formalization in Lean~4 with Mathlib is available at \url{https://github.com/bogdan27182/ucs-2}, with instructions for checking it. It covers
Theorem~\ref{thm:main} with the case of equality, the existence, uniqueness and
numerical value of $s_*$, the fact that the factor $x_a/(1+x_a)$ is attained,
and Corollaries~\ref{cor:two} and~\ref{cor:copies}. The formal proof follows
Sections~\ref{sec:dual}--\ref{sec:end}, except that Lemma~\ref{lem:gen} is
proved there by induction, without a random process, and that some estimates in
the proof of Lemma~\ref{lem:Psi} are different. The remarks in this section
are not formalized.

\paragraph{Use of generative AI.}
We used generative AI systems to find and review the proof, to write the
programs for the numerical checks and the Lean formalization, and to prepare
the manuscript. We directed the search
and take full responsibility for the manuscript.

\clearpage
\phantomsection
\addcontentsline{toc}{section}{\refname}
\bibliographystyle{amsplain}
\bibliography{biblio}
\authoraddresses
\end{document}